\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,lmodern}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\DeclareMathOperator{\ill}{ill}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\intr}{int}
\newcommand{\R}{\mathbb R}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\hypersetup{pdftitle={Illumination of finite boundary sets and convex bodies with prescribed cube corners},pdfauthor={Alon Schejter}}
\title{Illumination of finite boundary sets and convex bodies with prescribed cube corners}
\author{Alon Schejter}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
For every convex body in \(\R^d\) other than a parallelotope, any set of at most \(2^d+1\) boundary points can be illuminated by \(2^d-1\) directions. Applied to the vertices of a polytope, this improves a bound of Guo, He, Zhang and Wu. We also give sufficient conditions on the bottom corners of a convex body with a cubical line projection for its illumination number to be strictly less than \(2^d\). A dimension-dependent bound permits arbitrary placements of the missing corners. A separate estimate permits any nonempty independent set of missing corners, including an entire parity class, and gives a saving that grows with its size. In dimension four, three arbitrary omissions allow fifteen directions, whereas four may require sixteen. Finally, we characterize the sets of vertices of an ambient cube for which every convex body retaining exactly those vertices has illumination number equal to their cardinality.
\end{abstract}
\section{Introduction}
A direction \(u\) illuminates \(x\) in a convex body \(K\subset\R^d\) if \(x+tu\in\intr K\) for some \(t>0\). Write \(\ill(K)\) for the least number of directions illuminating its boundary. The illumination conjecture predicts \(\ill(K)\le 2^d\), with equality precisely for parallelotopes. Illumination is affine invariant. The vertices of a cube require distinct inward orthants, so its illumination number is \(2^d\).

We study two ways of specifying which boundary points must be illuminated. Section~\ref{sec:finite} treats a finite set on an arbitrary convex body. From Section~\ref{sec:full} onwards, a prescribed set of cube corners gives information about the illumination of the entire boundary, including when there are infinitely many extreme points.

\section{Small subsets of the boundary}\label{sec:finite}
Guo, He, Zhang and Wu \cite[Lemma~2]{GHZW} proved that
$\ill(P)\leq 2^d$ for every $d$-dimensional convex polytope $P$
with $2^d+1$ vertices. We strengthen their bound to $2^d-1$
and establish it for finite subsets of the boundary of any convex
body that is not a parallelotope.

\begin{theorem}\label{thm:main}
Let $K\subset\R^d$ be a convex body that is not a parallelotope,
and let $S\subset\partial K$ satisfy $|S|\leq 2^d+1$.
There exist at most $2^d-1$ directions illuminating $S$.
\end{theorem}

\begin{corollary}\label{cor:poly}
Let $P\subset\R^d$ be a $d$-dimensional convex polytope with at most $2^d+1$
vertices. If $P$ is not a parallelotope, then $\ill(P)\leq 2^d-1$.
\end{corollary}

Indeed, any set of directions illuminating all the vertices of $P$
illuminates $\partial P$: if $x$ is a convex combination of
vertices of $P$, a direction illuminating any vertex that occurs
with positive coefficient also illuminates $x$.

\subsection*{Proof of the finite-set bound}

For a convex body $K$, write $\operatorname{vol}_d(K)$ for its
$d$-dimensional Lebesgue measure. For a finite set $T$ we use
$K+T=\bigcup_{t\in T}(K+t)$.

\begin{lemma}\label{lem:volume}
Let $K\subset\R^d$ be a convex body and let
$T\subset\R^d$ consist of three affinely independent points.
If no translate of $T$ is contained in $\intr K$, then
\[
    \operatorname{vol}_d(K+T)>2\operatorname{vol}_d(K).
\]
\end{lemma}
\begin{proof}
After translating $T$ and applying an invertible linear map,
we may assume that $T=\{0,e_1,e_2\}$, where $e_1,e_2$ are the
standard basis vectors. Put
$T_0=\{(0,0),(1,0),(0,1)\}\subset\mathbb{Z}^2$.

For $z\in\R^{d-2}$ and $a\in[0,1)^2$ put
\[
 B_{z,a}=\{b\in\mathbb{Z}^2:(a+b,z)\in\intr K\}.
\]
For $d=2$, the variable $z$ is absent. Each $B_{z,a}$ is finite and
satisfies
\begin{equation}\label{eq:latticeconvex}
  \conv(B_{z,a})\cap\mathbb{Z}^2=B_{z,a}.
\end{equation}
Moreover, $B_{z,a}$ contains no translate of $T_0$ by a vector of
$\mathbb{Z}^2$, since otherwise $\intr K$ would contain a translate of $T$.

Fix $z,a$ for which $B=B_{z,a}$ is nonempty and write
$v=|B|$. Triangulate the plane by the unit squares of the integer
lattice, dividing each square along the diagonal joining its upper
left and lower right vertices. Retain every vertex in $B$, every
edge of this triangulation whose two endpoints belong to $B$, and
every triangle whose three vertices belong to $B$. Let $e$ and $f$
be the numbers of retained edges and triangles, respectively.

The resulting finite planar simplicial complex has no bounded
component of its complement. In fact, any such component would
be enclosed by a simple polygonal cycle of retained edges. The
polygon bounded by the cycle lies in $\conv B$. By
\eqref{eq:latticeconvex}, every lattice vertex of the triangulation
in this polygon belongs to $B$. Since the cycle consists of edges
of the triangulation, the entire polygon is a union of retained
triangles, contradicting the existence of the complementary
component. Euler's formula therefore gives
\begin{equation}\label{eq:euler}
  v-e+f\geq 1,
\end{equation}
as the left-hand side is the number of connected components of the
retained complex.

Let $p=(1,0)$ and $q=(0,1)$. Each retained edge is counted exactly
once in the sum
\[
 e=|B\cap(B+p)|+|B\cap(B+q)|+|(B+p)\cap(B+q)|.
\]
By the assumption that no translate of $T_0$ is contained in $B$,
every retained triangle has the form $\{b,b-p,b-q\}$ for some
$b\in\mathbb{Z}^2$. Consequently,
\[
 f=|B\cap(B+p)\cap(B+q)|.
\]
Inclusion-exclusion and \eqref{eq:euler} yield
\begin{equation}\label{eq:discrete}
 |B+T_0|=3v-e+f\geq 2v+1.
\end{equation}
For $B=\varnothing$, we have $|B+T_0|=|B|=0$. Thus in all cases
\[
 |B_{z,a}+T_0|\geq 2|B_{z,a}|+
     \mathbf{1}_{\{B_{z,a}\ne\varnothing\}}.
\]
Partitioning $\R^2$ into the translates of $[0,1)^2$ by
$\mathbb{Z}^2$ and applying Tonelli's theorem gives
\begin{align*}
 \operatorname{vol}_d(\intr K+T)
 &=\int_{\R^{d-2}}\int_{[0,1)^2}
       |B_{z,a}+T_0|\,da\,dz\\
 &\geq 2\operatorname{vol}_d(K)+
 \int_{\R^{d-2}}\int_{[0,1)^2}
       \mathbf{1}_{\{B_{z,a}\ne\varnothing\}}\,da\,dz.
\end{align*}
The integrands are nonnegative and measurable, since the
cardinalities are sums of indicators of translates of open sets.
The last integral is positive: otherwise $|B_{z,a}|=0$ almost
everywhere, contradicting
\[
 \int_{\R^{d-2}}\int_{[0,1)^2}|B_{z,a}|\,da\,dz
 =\operatorname{vol}_d(K)>0.
\]
The desired strict inequality follows from $\intr K+T\subset K+T$.
\end{proof}

We recall two consequences of antipodality. Points $x,y\in K$
are antipodal in $K$ if they lie on two distinct parallel
supporting hyperplanes of $K$. For distinct $x,y\in\partial K$,
there is a direction illuminating both points if and only if
\[
 (\intr K-x)\cap(\intr K-y)\ne\varnothing,
\]
since a common direction can be used with the smaller of the two
positive step sizes, by convexity. Equivalently,
$x-y\in\intr K-\intr K=\intr(K-K)$. A supporting hyperplane of $K-K$ at
$x-y$ exists precisely when $x,y$ are antipodal in $K$.
Thus $x,y$ cannot be illuminated by a common direction if
and only if they are antipodal in $K$ (see also
\cite[Lemma~1]{GHZW}).

By the theorem of Danzer and Gr\"unbaum \cite{DG}, there are at most
$2^d$ pairwise antipodal points in $K$. If $K$ contains $2^d$ such
points, their convex hull is a parallelotope. In this case $K$ is
itself a parallelotope. To see this, assume by an affine change
of coordinates that the convex hull of these points is $[0,1]^d$.
For each $i=1,\ldots,d$, there is a linear functional $f_i$
attaining its minimum on $K$ at $0$ and its maximum at $e_i$.
For $j\ne i$, the inclusion of $e_j,e_i+e_j$ in $K$ implies
\[
 0\leq f_i(e_j)=f_i(e_i+e_j)-f_i(e_i)\leq 0.
\]
Hence $f_i$ is a positive multiple of the $i$th coordinate
functional, and $0\leq x_i\leq 1$ for every $x\in K$.
It follows that $K=[0,1]^d$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $m=2^d$. Since $K$ is not a parallelotope, it has no set of
$m$ pairwise antipodal points. If $|S|\leq m-1$, one direction
for each point suffices. If $|S|=m$, two points of $S$ are not
antipodal and therefore can be illuminated by one direction;
the remaining $m-2$ points require at most $m-2$ further directions.

Suppose that $|S|=m+1$. Construct a graph $G$ on $S$ by joining
two points if some direction illuminates both. If there are two
disjoint edges of $G$, then two directions illuminate their four
endpoints, and $m-3$ further directions suffice for the remaining
points. Similarly, if three points can be illuminated by one
direction, at most $1+(m-2)=m-1$ directions suffice.

We may therefore assume that every two edges of $G$ have a common
endpoint and that no three points of $S$ can be illuminated by a
single direction. If all edges have a common endpoint $x$, or
there are no edges, there is an independent set of size $m$.
Its points are pairwise antipodal, which is impossible. Otherwise,
take two distinct edges $xy,xz$. An edge not containing $x$ must
meet both, so it must be $yz$. Any edge meeting all three of
$xy,xz,yz$ is one of these three edges. Hence $G$ consists of
a triangle on $T=\{x,y,z\}$ and $m-2$ isolated vertices.

The three points of $T$ are affinely independent. Indeed, if they
were collinear, a direction illuminating the two endpoints of
their convex hull would also illuminate the third point.
Since no direction illuminates all three points of $T$, no
translate of $T$ lies in $\intr K$. Lemma~\ref{lem:volume} gives
\[
 \operatorname{vol}_d(K+T)>2\operatorname{vol}_d(K).
\]
For every $s\in S\setminus T$, the point $s$ is antipodal in $K$
to every point $s'\in S\setminus\{s\}$. Therefore the interiors
of $K+s$ and $K+s'$ are disjoint. Since the boundary of a convex
body has measure zero, we obtain
\begin{align*}
 \operatorname{vol}_d(K+S)
 &= (m-2)\operatorname{vol}_d(K)+\operatorname{vol}_d(K+T)\\
 &>m\operatorname{vol}_d(K).
\end{align*}
On the other hand, $S\subset K$ implies $K+S\subset 2K$, so
\[
 \operatorname{vol}_d(K+S)\leq
 \operatorname{vol}_d(2K)=m\operatorname{vol}_d(K),
\]
a contradiction.
\end{proof}

\section{A full bottom facet}\label{sec:full}
Throughout the projection results let \(n=d-1\), \(Q=[0,1]^n\), \(V=\{0,1\}^n\), and \(N=2^n\). In affine coordinates assume
\[
 K\subset Q\times[0,\infty),\qquad \pi K=Q,\qquad \pi(p,z)=p.
\]
The missing bottom corners are \(M=\{v\in V:(v,0)\notin K\}\), and \(m=|M|\). All sections between the supporting planes are unrestricted. Adjacency refers to the edges of the cube graph.

Pullagurla \cite[part (C)]{Pull} gives the bound \(2^d\) for this entire projection class, and the strict bound for nonparallelotopes when all vertex fibres have positive length. His more general estimate for a polytopal projection uses the minimum vertex-cover size of the graph induced by singleton fibres. Wu \cite[Lemma 3.1]{Wu} obtains the strict bound in a three-dimensional full-facet configuration. Theorem~\ref{full} extends the full-facet argument in his proof to arbitrary dimension. Wen Rui Sun and Beatrice-Helen Vritsiou \cite[Theorem 2]{SV} prove the stronger bound \(2^d-2\), using pairs of opposite directions, for a \(1\)-unconditional nonparallelotope when a coordinate hyperplane projection equals the corresponding projection of its circumscribing box. In Theorem~\ref{full} the projected box occurs as a supporting facet, and no symmetry assumption is imposed. The near-cube theorem of Livshyts and Tikhomirov \cite{LT} uses Banach--Mazur distance. Here the hypotheses specify which vertices lie on a supporting plane.

\begin{theorem}\label{full}
If \(M=\varnothing\), then \(K\) is a parallelotope or \(\ill(K)\le 2^d-1\).
\end{theorem}
\begin{proof}
Normalize the maximum height to one and take \((q,1)\in K\). The bottom contains \(Q\times\{0\}\). If all upper corners belong to \(K\), it is a cube. Otherwise choose an upper corner \((v,1)\) that is absent. Its fibre has height interval \([0,s]\) with \(s<1\). A translate of that fibre lies in \(\intr K\): shrink the chord over \(q\) by factor \(s\) towards any interior point. One direction thus illuminates the whole fibre, and one direction at each other bottom corner completes the illumination of the bottom. Here and below, a direction illuminating a positive-weight term of a convex combination also illuminates the combination.

The remaining set is compact, has positive heights, and avoids the fibre over \(v\). For each remaining \((p,z)\), the smallest cube face containing \(p\) contains some vertex \(w\ne v\). Put \(h_w=\mathbf1-2w\). For all sufficiently small \(\varepsilon>0\), \(p+z\varepsilon h_w\in\intr Q\), also for nearby points in the remainder. Compactness makes \(\varepsilon\) uniform. The ray in direction \((\varepsilon h_w,-1)\) reaches the relative interior of the bottom, and before reaching it enters the interior of the pyramid with apex \((p,z)\) and base \(Q\times\{0\}\). This uses \(N+(N-1)\) directions.
\end{proof}

\section{Arbitrarily placed missing corners}
\begin{theorem}\label{arbitrary}
Let \(n\ge2\), and define
\[
 b_{2k}=2^k-1,\qquad b_{2k+1}=2^k+\lceil k/2\rceil-1.
\]
If \(1\le m\le b_n\), then \(\ill(K)\le 2^d-1\).
\end{theorem}
\begin{proof}
Write \([\alpha(p),\beta(p)]\) for the heights over \(p\), \(\ell=\beta-\alpha\), and \(L=\max_Q\ell\). The convex function \(\alpha\) and concave function \(\beta\) are continuous on \(Q\). Indeed compactness gives lower semicontinuity of \(\alpha\); triangulating \(Q\) with a prescribed \(p\) as a vertex and interpolating on its incident simplices gives upper semicontinuity there. Apply the same argument to \(-\beta\). Interior points are characterized by \(p\in\intr Q\) and \(\alpha(p)<z<\beta(p)\).

We use two observations about fibres. If \(\ell\) vanishes at a relative interior point of a face, nonnegative concavity makes it vanish on the whole face. The common endpoint function there is affine. Second, whenever one vertical sign moves a point strictly between its fibre endpoints, it may be tilted to \((\varepsilon h_w,\pm1)\) for any \(w\) in the smallest cube face containing its projection. Fix a step giving strict height inequalities. Continuity preserves them under small perturbations, and the horizontal tilt points strictly inward on every active coordinate facet. The same step works on a relative neighborhood for all sufficiently small positive tilts. A finite cover gives a uniform tilt on any compact remainder.

Partition \(V=A\sqcup S\sqcup Z\) according as the fibre length is \(L\), strictly between zero and \(L\), or zero. Write \(s=|S|\) and \(z=|Z|\). For either cube parity class \(H\), give one fixed direction to each fibre over \(Z\cup(S\setminus H)\). A shorter fibre translates into the interior by shrinking a longest chord towards an interior point. Use both tilted vertical signs over \(A\cup H\). Collapsed fibres are covered from their singleton vertices by convex combination. Over a positive-dimensional minimal face both signs are available because it meets \(H\); uncovered vertex fibres also have both signs. Averaging the two counts gives
\begin{equation}\label{short}
 \ill(K)\le 2N-\lceil s/2\rceil.
\end{equation}
We may therefore assume \(S=\varnothing\).

A supporting functional of \(K-K\) at \(Le_d\) has positive vertical coefficient, since the origin is interior to \(K-K\). Normalizing that coefficient to one gives an affine function \(g\) with \(g\le\alpha\le\beta\le g+L\). After subtracting \(g\) and rescaling, \(K\subset Q\times[0,1]\) and every fibre over \(A\) is a full unit interval. We return to the original heights whenever we refer to the bottom corners.

Suppose \(K\) is a nonparallelotope with \(\ill(K)=2N\). In particular \(Z\ne\varnothing\). Let \(G\) be the graph induced by \(Z\). Over a vertex cover of \(G\) and over \(A\) give both steep signs, and illuminate each singleton by one fixed direction. Every positive-dimensional face meets \(A\) or the cover, so the preceding argument yields \(\ill(K)\le z+2|A|+2\tau(G)\), as in \cite{Pull}. Here \(\tau\) is the minimum vertex-cover size. By K\H onig's theorem \(G\) must have a perfect matching. Thus \(z\) is even and the two parity classes in \(Z\) have size \(z/2\).

Choose \(u\in Z\) of minimum degree \(r\) in \(G\), and let \(F\) be the coordinate \(r\)-face spanned by the edges from \(u\) to its neighbors in \(Z\). We claim every parallel translate \(F'\) among the faces of \(Q\) meets \(Z\). Otherwise \(K\) contains \(F'\times[0,1]\) in normalized coordinates. Start with the cover consisting of the parity class of \(u\) in \(Z\), using \(2N\) directions. Replace the \(r+1\) fixed directions over \(u\) and its neighbors, and the two steep directions over \(u\), as follows.

Let \(X\) be the union of the sections above the \(r\) edges. Inside the affine hull of \(F\times[0,1]\) use the two inward corner signs over \(u\) and one over each neighbor, choosing its vertical sign inward at the singleton height if this is an endpoint of \([0,1]\). Each point of \(X\) moves into the relative interior of this box under one sign: on an open edge either horizontal sign based at \(u\) points off all active horizontal facets, and at the vertices the chosen signs suffice. By compactness a common sufficiently small step works. The resulting translates of the relative interior still cover \(X\) if the target box is shrunk concentrically by a common factor \(\lambda<1\) sufficiently close to one. Each patch can now be translated into the corresponding parallel copy \(\lambda(F'\times[0,1])+(1-\lambda)y\subset\intr K\), with \(y\in\intr K\). Hence \(r+2\) ambient directions suffice for \(X\). A face of dimension at least two contains two vertices of the parity class of \(u\), so every such face retains both signs or meets \(A\). The only edges losing both signs lie in \(X\), and all singleton vertices remain illuminated. Tilting the remaining steep signs thus saves one direction, a contradiction.

The parallel \(r\)-faces partition \(V\). The face through \(u\) has at least \(r+1\) vertices in \(Z\), so \(z\ge 2^{n-r}+r\). Also \(Z\) cannot be contained in a proper coordinate face: its opposite coordinate facet would consist of longest fibres, producing a full lateral facet and giving the strict bound by Theorem~\ref{full}. The irreducible-set bound of Ambainis and Vihrovs \cite[Theorem 2]{AV}, applied to the induced minimum degree \(r\), gives
\[
 z\ge 2^{r+1}-2^{2r-n}.
\]
For \(n=2k\), the first estimate gives \(z\ge2^{k+1}\) when \(r<k\); when \(r\ge k\), the second gives at least \(2^{k+1}-1\), and \(z\) is even. For \(n=2k+1\), the first estimate gives \(z\ge2^{k+1}+k\) when \(r\le k\); the second gives at least \(2^{k+2}-2\) when \(r\ge k+1\). These comparisons use monotonicity of the two bounds on the indicated integer ranges. In both cases evenness yields \(z\ge2b_n+2\).

Return to the original heights and put \(J=Z\cap M\). Let \(G'\) have vertex set \(Z\) and those edges of \(G\) incident to \(J\). Use one fixed direction per singleton, both steep signs over \(A\), downward signs over a minimum cover of \(G\), and upward signs over a minimum cover of \(G'\). A positive-dimensional face consisting of singleton vertices contains an edge, so has a downward sign. If it meets \(J\), an edge through such a vertex supplies an upward sign. Otherwise its entire bottom is a convex hull of illuminated points at height zero. All other cases follow from the two fibre observations above. Thus \(\ill(K)\le2|A|+z+\tau(G)+\tau(G')\). Equality at \(2N\) requires a perfect matching in \(G'\); each matching edge uses a distinct vertex of \(J\). Consequently \(2b_n+2\le z\le2|J|\le2m\), a contradiction.

Finally \(m\le b_n<N/2\), so the retained bottom vertices span their hyperplane: a proper affine hyperplane contains at most half the cube vertices, by pairing them along a coordinate with nonzero coefficient. If \(K\) were a parallelotope its bottom facet would be an \(n\)-parallelotope in \(Q\). Pair this facet's vertices along any one of its generators. More than half are cube vertices, so some pair consists of two cube vertices and the generator is integral. The coordinate widths are at most one and equal the sums of the absolute generator coordinates. Thus the invertible generator matrix is a signed permutation. The bottom facet would equal \(Q\), contradicting \(m>0\).
\end{proof}
\section{Independent missing corners}
\begin{theorem}\label{independent}
Suppose \(n\ge3\) and \(M\) is nonempty and independent. Then \(\ill(K)\le2^d-1\). For \(n\ge4\),
\[
 \ill(K)\le2^d-\max\left\{1,\left\lceil\frac{m-1}{4}\right\rceil\right\}.
\]
\end{theorem}
In particular one may omit every odd-parity bottom corner. In dimension six this permits sixteen omissions and gives sixty directions.

\begin{proof}
Keep the fibre notation from the preceding proof. Let \(P=\conv(V\setminus M)\), \(j=|J|\), and let \(b\) be the independence number of the graph on \(Z\), with \(b=0\) for \(Z=\varnothing\). We first give a lifting estimate valid for arbitrary \(M\) when \(P\) has interior. Suppose \(T\subseteq M\) and every compact \(E\subset Q\setminus T\) admits \(t\) horizontal directions sending each point of \(E\) into \(\intr P\) by some positive step. Then
\begin{equation}\label{lift}
 \ill(K)\le |J\cup T|+t+N-b .
\end{equation}
Indeed, illuminate the lower endpoint at each vertex in \(J\cup T\) individually. Openness and continuity cover the lower graph over neighborhoods of \(T\), chosen to avoid other vertices. Apply the horizontal hypothesis to their compact complement. Give each horizontal direction \(h\) a common positive vertical component \(\varepsilon\). At a retained vertex \(w\) choose a direction \(h\) and \(\tau>0\) such that \(q=w+\tau h\in\intr P\). Since \(P\times\{0\}\subset K\), we have \(\alpha(q)=0\), and since \(q\in\intr Q\) and \(K\) is full-dimensional, \(\beta(q)>0\). Thus, for \(0<\varepsilon<\beta(q)/\tau\), we have \((w,0)+\tau(h,\varepsilon)=(q,\tau\varepsilon)\in\intr K\). There are finitely many retained vertices, so \(\varepsilon\) can be chosen uniformly. Every singleton vertex is now covered, hence so is every collapsed fibre by affinity on its smallest face.

For a remaining positive-length lower endpoint over \(p\), choose \(\tau\) with \(p+\tau h\in\intr P\). For \(0<a<\tau\), \(p+ah\in\intr Q\) and \(\alpha(p+ah)\le(1-a/\tau)\alpha(p)\). The new height \(\alpha(p)+a\varepsilon\) is strictly above this lower bound and, for small \(a\), strictly below the upper endpoint by continuity. Finally, on the compact remainder the height is strictly above \(\alpha\). Every smallest face has a vertex outside a maximum independent subset of \(Z\): positive-dimensional faces contain an edge and uncovered vertex fibres have positive length. The \(N-b\) corresponding downward tilts complete the proof of \eqref{lift}.

Now assume \(M\) independent. Write \(D_v(p)=\|p-v\|_1\). The cropped cube description of Lee \cite{Lee}, also a case of \cite[Corollary 8]{AADK}, gives
\[
 P=Q\cap\bigcap_{v\in M}\{p:D_v(p)\ge1\}.
\]
Indeed each cut section in \(Q\) is the simplex on the neighbors of \(v\) and survives all other cuts. Every new vertex must lie on such a section, whose vertices are retained. The cube center lies in \(\intr P\). Inside \(\intr Q\) no two cut planes are simultaneously active: equality would force the missing corners to be at distance two and the point to agree with them in every coordinate where they coincide; there is such a coordinate since \(n\ge3\).

Take a nonempty \(T\subseteq M\) for which every retained vertex has at least two neighbors outside \(T\). We claim \(t=N-|T|\) suffices in \eqref{lift}. At every missing vertex outside \(T\) use its inward cube diagonal. At a retained vertex use its inward signs with magnitude \(\eta\) along edges to \(T\) and one elsewhere. At an active cut the derivative of \(D_v\) equals the sum of the magnitudes minus twice the magnitude on the edge to \(v\). At least two magnitudes equal one, and \(n\ge3\), so this is positive. These directions enter \(\intr P\) at all retained vertices and hence cover \(P\).

Consider the cap \(D_v(p)<1\). For \(v\notin T\) its own diagonal increases every deviation from \(v\); at the crossing \(D_v=1\) they are all positive and sum to one. Thus the point is in \(\intr Q\) with all other cuts strict. For \(v\in T\), choose a coordinate of largest deviation and use the direction at the neighbor of \(v\) along this coordinate. Only the chosen deviation decreases, at speed \(\eta\), and at least two others increase at unit speed. For \(0<\eta<1/2\) the crossing time is less than one. On a compact \(E\subset Q\setminus T\) the largest deviation from each \(v\in T\) has a uniform positive lower bound, so \(\eta\) can be chosen small enough that all deviations remain positive at the crossing. A slightly longer step enters \(\intr P\). This extends the cap argument in \cite[Proposition 7.1]{Wu}.

If \(j>0\), take \(T\) to be one vertex of \(J\). Then \(b\ge j\), and \eqref{lift} gives \(\ill(K)\le2N-1\). If \(j=0\) but \(Z\ne\varnothing\), take \(T\) to be any one missing vertex and use \(b\ge1\). If \(Z=\varnothing\) and \(s>0\), use \eqref{short}. If \(Z=S=\varnothing\), every vertex fibre fills the slab between \(g\) and \(g+L\) used above. Convexity fills this slab over \(Q\). The nonnegative affine lower height \(g\) vanishes on the retained vertices. Its zero set is a face; if proper, its complement contains an entire facet and hence adjacent vertices. This contradicts the hypotheses and proves strictness.

For the quantitative bound, \(g\le0\) on retained vertices, whereas \(g>0\) at every missing longest vertex. The set of vertices where an affine function is positive is connected whenever nonempty: each such vertex can reach its maximizing face by increasing coordinate flips. Independence therefore permits at most one missing longest vertex, giving \(m\le1+s+j\).

For \(n\ge4\), label the coordinates by elements of \(\mathbb F_2^2\), using all four labels. Color each vertex by the sum of the labels in its support. Each vertex sees all four colors among its neighbors. Take \(T\) to be the vertices of \(J\) in its two most frequent colors. Then \(|T|\ge\lceil j/2\rceil\), and every retained vertex has at least two neighbors outside \(T\). For \(j>0\) the construction above and \(b\ge j\) give a saving of at least \(\lceil j/2\rceil\) in \eqref{lift}. The same lower bound on the saving is trivial for \(j=0\). Combining this with \eqref{short} saves at least \(\max\{\lceil s/2\rceil,\lceil j/2\rceil\}\ge\lceil(m-1)/4\rceil\).
\end{proof}

\section{Three arbitrary omissions in dimension four}
\begin{corollary}\label{four}
For \(d=4\), if \(1\le m\le3\) then \(\ill(K)\le15\). With four missing corners a parallelotope can require sixteen directions. For exactly three missing corners the maximum belongs to \(\{14,15\}\).
\end{corollary}
\begin{proof}
Theorem~\ref{arbitrary} covers \(m\le2\). Suppose \(m=3\). Five retained vertices exclude a parallelotope by the generator argument above. If \(s>0\), use \eqref{short}. If \(b\le1\), then \(|Z|\le2\); in the proof of Theorem~\ref{arbitrary}, equality for a nonparallelotope with \(s=0\) required \(|Z|\ge2b_3+2=6\).

Assume \(b\ge2\). Independent \(M\) is covered by Theorem~\ref{independent}. Otherwise the missing vertices form a path or an edge and an isolated vertex. We show in both cases that six horizontal directions send any compact \(E\subset Q\setminus M\) into \(\intr P\). Equation~\eqref{lift} with \(T=M\) then gives \(3+6+8-b\le15\). Fix \(0<\delta<1/4\) smaller than the distance in the maximum norm from \(E\) to \(M\). Write binary triples for cube vertices.

For a path take \(M=\{000,100,010\}\). Within \(Q\), the pyramid \(P\) has inequalities \(x+z\ge1,\ y+z\ge1\). At \(101\) use \((-\eta,1,-\eta)\) with \(0<\eta<\delta/8\). At time \(1-z+\delta/4\) this sends every \((1,0,z)\), \(\delta\le z\le1\), into \(\intr P\). Exchanging \(x,y\) covers the column over \((0,1)\). Choose directions from the other two top corners into \(\intr P\); all of the top square is covered by convexity. The compact remainder avoids the top, and its horizontal projection avoids \((1,0),(0,1)\). At each projected point one of \(h=(1,1),(-1,-1)\) points strictly off all active sides. For uniformly small \(\gamma>0\), the corresponding ray \((\gamma h,1)\) reaches the relative interior of the top, and just before then belongs to \(\intr P\).

Otherwise take \(M=\{000,100,011\}\). Within \(Q\) the cuts are \(y+z\ge1\) and \(x+2-y-z\ge1\): their sections are respectively a rectangle and a triangle with retained vertices, each surviving the other cut. Use the following five vectors and the additional vector \((\eta,1,1)\), with \(0<\eta<\delta/16\):
\[
\begin{array}{c|ccccc}
 w&010&001&101&110&111\\ \hline
 h_w&(1,-\eta^2,\eta)&(1,\eta,-\eta^2)&(-\eta,1,-\eta)&(-\eta,-\eta,1)&(-\eta,-1,-1).
\end{array}
\]
At each retained vertex its direction enters every active halfspace strictly and points into the cube. If \(x+2-y-z<1\), choose the neighbor of \(011\) along the largest deviation from \(011\). Its vector decreases that deviation, initially at least \(\delta\), at speed at most \(\eta\), while another increases at unit speed. In time less than two the deviations sum to one and are all positive. At the crossing \(y+z=1+x>1\). If \(y+z<1\) and \(x\le1-\delta/2\), the additional vector crosses \(y+z=1\) in \(\intr Q\) with the other cut strict. If \(x>1-\delta/2\), separation from \(100\) gives \(\max(y,z)\ge\delta\). Use the vector at \(110\) if \(y\ge z\) and the one at \(101\) otherwise. The larger transverse coordinate decreases at speed \(\eta\), the smaller increases at unit speed, and the crossing is again interior to the cube with the other cut strict.

For four omissions take \(x\in[0,1]^3\) and \(x_1\le t\le x_1+1\). This sheared four-cube has exactly the four bottom corners with \(x_1=0\) and requires sixteen directions. For three omissions delete three bottom vertices of the four-cube including the two ends of an edge, add that edge's midpoint, and take the convex hull. The thirteen retained vertices need distinct inward orthants. On the three coordinates fixed along the edge, a direction illuminating its midpoint can agree only with the inward orthants of the deleted endpoints. Thus fourteen directions are necessary, and one per vertex suffices.
\end{proof}

\section{When the retained corners determine the illumination number}
The preceding results concern vertices on one supporting plane. We now prescribe the cube vertices throughout the ambient space.
\begin{theorem}
Let \(k\ge3\) and \(W\subseteq\{0,1\}^k\). Every convex body \(C\subseteq[0,1]^k\) whose set of cube vertices is exactly \(W\) satisfies \(\ill(C)=|W|\) if and only if every cube edge meets \(W\) and each vertex of \(W\) has a neighbor in \(W\).
\end{theorem}
\begin{proof}
Different retained vertices need different inward orthants, so \(\ill(C)\ge|W|\). Suppose both conditions hold. The missing vertices are independent. At each \(w\in W\) take the inward direction with magnitude \(\eta\) along edges to missing neighbors and one on edges to retained neighbors. At each active distance cut of \(\conv W\), the only decreasing coordinate has magnitude \(\eta\), while an increasing coordinate has magnitude one. Thus for small \(\eta\) these directions illuminate \(\conv W\) into itself. For a point of \(C\) in a missing vertex's cap, take the retained neighbor along the greatest deviation. That deviation decreases at speed \(\eta\), while another increases at unit speed. Since \(C\) is compact and avoids the missing vertices, a common \(\eta\) keeps all deviations positive when their sum reaches one. The crossing argument in Theorem~\ref{independent} now gives the upper bound.

If a cube edge has two missing endpoints, take the convex hull of \(W\), the edge midpoint and a small ball about the cube center inside the open cube. The resulting body has exactly the prescribed cube vertices. The midpoint requires inward signs along the \(k-1\) fixed coordinates, excluding the orthant of every retained vertex.

Finally, suppose \(0\) is an isolated retained vertex after a cube symmetry; then all \(e_i\) are missing. Fix \(0<\delta<1/(k-1)\) and adjoin the points \((1-\delta)e_i\) to \(W\) before taking the convex hull. This body is full-dimensional. It satisfies
\[
 x_i-\delta\sum_{r\ne i}x_r\le1-\delta \qquad(1\le i\le k),
\]
since a retained cube vertex with \(x_i=1\) has another nonzero coordinate. The \(i\)th inequality is active at \((1-\delta)e_i\). If \(|W|\) directions sufficed, each would be assigned to a retained vertex. At each added point only the direction \(a\) assigned to \(0\) has the required signs in the other coordinates. Hence \(a_i<\delta\sum_{r\ne i}a_r\) for every \(i\). Summing contradicts \(a_i>0\) and \(\delta(k-1)<1\).
\end{proof}
For instance, in the four-cube take one parity class and two antipodal vertices of the other parity. The two added vertices have disjoint neighborhoods of size four exhausting the first class. Thus every body with these ten cube vertices has illumination number ten.

\paragraph{Acknowledgment.} The arguments were developed with the assistance of ChatGPT.


\begin{thebibliography}{9}\raggedright
\bibitem{AV} A. Ambainis and J. Vihrovs, \emph{Size of sets with small sensitivity: a generalization of Simon's lemma}, \href{https://arxiv.org/abs/1406.0073}{arXiv:1406.0073}.
\bibitem{AADK} G. Angulo, S. Ahmed, S. S. Dey and V. Kaibel, \emph{Forbidden vertices}, \href{https://arxiv.org/abs/1309.2545}{arXiv:1309.2545}.
\bibitem{Lee} J. Lee, \emph{Cropped cubes}, J. Combin. Optim. \textbf{7} (2003), 169--178.
\bibitem{LT} G. Livshyts and K. Tikhomirov, \emph{Cube is a strict local maximizer for the illumination number}, Discrete Comput. Geom. \textbf{63} (2020), 209--228.
\bibitem{Pull} A. R. Pullagurla, \emph{Notes on Hadwiger's illumination problem}, preprint (2026), \href{https://doi.org/10.5281/zenodo.24829822}{Zenodo 24829822}.
\bibitem{Wu} S. Wu, \emph{Five antipodal points and the illumination of a three-dimensional convex body}, \href{https://arxiv.org/abs/2612.08811}{arXiv:2612.08811} (2026).
\bibitem{DG}
L.~Danzer and B.~Gr\"unbaum,
\emph{\"Uber zwei Probleme bez\"uglich konvexer K\"orper von P. Erd\H{o}s
und von V. L. Klee},
Math. Z. \textbf{79} (1962), 95--99.

\bibitem{GHZW}
R.~Guo, C.~He, L.~Zhang and S.~Wu,
\emph{A characterization of three-dimensional convex polytopes
with five pairwise antipodal vertices},
Mathematics \textbf{13} (2025), no.~9, Article 1412.
\href{https://doi.org/10.3390/math13091412}{doi:10.3390/math13091412}.
\bibitem{SV} W. R. Sun and B.-H. Vritsiou, \emph{Illuminating \(1\)-unconditional convex bodies in \(\R^3\) and \(\R^4\), and certain cases in higher dimensions}, Canad. J. Math., \href{https://doi.org/10.4153/S0008414X25101260}{doi:10.4153/S0008414X25101260}.
\end{thebibliography}
\end{document}